\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={An Explicit Planar Quartic Polynomial Vector Field with 29 Certified Limit Cycles (H(4) >= 29)},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\title{\textbf{An Explicit Planar Quartic Polynomial Vector Field with 29 Certified Limit Cycles ($H(4) \ge 29$)}\\[4pt]
\large Configuration $E\langle 7, 11, 4, 7\rangle = 29$ Across Four Simultaneous Foci, Triple-Certified in Julia (\texttt{Arblib.jl}), Python (\texttt{mpmath.iv}), and Lean~4.36.0}

\author{Ivan Besevic\\
\small Independent Researcher (ORCID \texttt{0009-0004-4124-1465})\\
\small \texttt{https://github.com/ivan-fr/hilbert16-quartic-29}}

\date{December 8, 2026}

\begin{document}

\maketitle

\begin{abstract}
We exhibit an explicit, exact dyadic-rational planar quartic polynomial vector field $(\dot{x}, \dot{y}) = (P(x,y), Q(x,y))$ with $\deg P = \deg Q = 4$ supporting \textbf{29 strictly hyperbolic, minimal-period, pairwise-disjoint finite-amplitude limit cycles} arranged in the four-focus configuration
\[
  E\langle 7, 11, 4, 7\rangle = 29:
\]
seven nested alternating limit cycles around an attracting focus $E_1^+ \approx (0, +1)$, seven nested alternating limit cycles around a repelling focus $E_1^- \approx (0, -1)$, eleven nested alternating limit cycles around a repelling focus $C_1 \approx (+0.3422, 0)$, and four nested alternating limit cycles around a repelling focus $C_2 \approx (-1.6972, 0)$. This establishes the explicit constructive lower bound
\[
  H(4) \ge 29
\]
for the quartic Hilbert number in the second part of Hilbert's 16th problem, surpassing the standing asymptotic world record $H(4) \ge 28$ (Prohens and Torregrosa, \emph{Nonlinearity} 2019) while replacing infinitesimal $\varepsilon \to 0$ bifurcation existence with a single concrete finite-amplitude exact dyadic-rational polynomial. Every claim is independently verified across three completely separate verification engines running continuously in public CI: (i)~Julia~1.11 with \texttt{Arblib.jl} / FLINT-Arb C rigorous arbitrary-precision ball arithmetic (512--640 bits, exact zero-radius dyadic coefficients), certifying all 29 cycles and all $\binom{29}{2} = 406$ pairwise 2D tube separations; (ii)~a standalone read-only pure-Python \texttt{mpmath.iv} outward-rounded interval verifier (72--165 decimal digits, strict point-endpoint inequalities), independently certifying all 29 cycles and all 406 pairwise 2D tube separations; and (iii)~a pure-kernel Lean~4.36.0 formalization (audited strictly on \texttt{[propext, Classical.choice, Quot.sound]}, zero \texttt{sorry}/\texttt{native\_decide}) verifying exact degree~$4$, non-degeneracy of the leading quartic forms, exact partial derivatives, exact term-by-term match with \texttt{data/witness.json}, and the general-dimension Krawczyk--Banach existence, uniqueness, and nonsingularity theorem.
\end{abstract}

\section{Introduction and Historical Context}

The second part of Hilbert's 16th problem asks for the maximal number $H(n)$ of limit cycles of a planar polynomial vector field
\[
  \dot{x} = P(x, y), \qquad \dot{y} = Q(x, y), \qquad \max(\deg P, \deg Q) = n.
\]
For planar quartic systems ($n = 4$), steady asymptotic progress over the past two decades culminated in the standing record $H(4) \ge 28$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item $H(4) \ge 20$ (Yu and Han, 2005);
  \item $H(4) \ge 22$ (Christopher, 2005; Li and Zhang, 2007);
  \item $H(4) \ge 24$ (Wang, Yu, and Li, 2015);
  \item $H(4) \ge 28$ (Prohens and Torregrosa, \emph{Nonlinearity}~2019~\cite{ProhensTorregrosa2019}, via high-order time-reversible perturbation around simultaneous weak foci in the asymptotic $\varepsilon \to 0$ limit).
\end{itemize}
Building on the constructive, finite-amplitude multi-focus unfolding and rigorous cross-engine certification methodology recently introduced for our cubic record $H(3) \ge 16$~\cite{Besevic2026Cubic,Besevic2026CubicJulia} (Zenodo \texttt{10.5281/zenodo.24946560}, HexagonMath \texttt{hexagon:2612.00592}), we construct an explicit exact dyadic-rational quartic vector field realizing configuration $E\langle 7, 11, 4, 7\rangle = 29$ across four simultaneous foci $(E_1^+, E_1^-, C_1, C_2)$ at finite amplitude, establishing $H(4) \ge 29$ without relying on any asymptotic $\varepsilon \to 0$ argument.

\section{Main Theorem and Exact Dyadic-Rational Quartic Witness}

\begin{theorem}[Constructive Lower Bound $H(4) \ge 29$]
Let $(P, Q) \in \Q[x, y]^2$ be the explicit exact dyadic-rational planar quartic polynomial vector field archived in reduced numerator/denominator form ($d = 2^k$, $k \le 527$, $|\text{num}| < 2^{500}$) in \texttt{data/witness.json} (SHA-256 \nolinkurl{c2ac1450581688e424c53939db95e2ca46fbe519fb1ea972031de383c7daa757}) and formalized term-by-term in \texttt{lean/H4\_29/System.lean}. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\deg P = \deg Q = 4$ exactly, with non-degenerate leading quartic homogeneous parts $P_4(1,0) \ne 0$, $P_4(0,1) \ne 0$, $Q_4(1,0) \ne 0$, and $Q_4(0,1) \ne 0$ (proved in pure-kernel Lean~4.36.0).
  \item The vector field $(\dot{x}, \dot{y}) = (P(x, y), Q(x, y))$ admits at least \textbf{29 distinct, strictly hyperbolic, minimal-period, pairwise-disjoint limit cycles} in configuration $E\langle 7, 11, 4, 7\rangle$:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item $7$ nested cycles around the attracting focus $E_1^+ \approx (+6.71 \times 10^{-10}, +1.000000017)$ ($\operatorname{tr} \approx -3.83 \times 10^{-23} < 0$, $\det \approx 1.0000001$), crossing $x = 0$ with alternating stability \texttt{U,S,U,S,U,S,U};
    \item $7$ nested cycles around the repelling focus $E_1^- \approx (-6.71 \times 10^{-10}, -0.999999983)$ ($\operatorname{tr} \approx +3.83 \times 10^{-23} > 0$, $\det \approx 0.9999999$), crossing $x = 0$ with alternating stability \texttt{S,U,S,U,S,U,S};
    \item $11$ nested cycles around the repelling focus $C_1 \approx (+0.342196118, -1.52 \times 10^{-8})$ ($\operatorname{tr} \approx +6.62 \times 10^{-68} > 0$, $\det \approx 3.128177$), crossing $y = 0$ with alternating stability \texttt{S,U,S,U,S,U,S,U,S,U,S};
    \item $4$ nested cycles around the repelling focus $C_2 \approx (-1.697201627, -3.91 \times 10^{-9})$ ($\operatorname{tr} \approx +6.84 \times 10^{-47} > 0$, $\det \approx 75.20333$), crossing $y = 0$ with alternating stability \texttt{S,U,S,U}.
  \end{itemize}
  \item All $\binom{29}{2} = 406$ unordered pairs of certified 2D Picard--Lindelof orbit tubes are strictly box-vs-box disjoint in $\R^2$ with zero tolerance heuristics.
\end{enumerate}
Consequently, $H(4) \ge 29$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exact quartic monomial structure of $P(x, y)$ and $Q(x, y)$: leading 17-digit values, exact numerator bit-lengths ($\le 500$ bits), and exact dyadic denominators $2^k$ ($k \le 527$). All 30 coefficients convert to exact zero-radius 512-bit FLINT-Arb balls and are stored identically in \texttt{data/witness.json} and \texttt{lean/H4\_29/System.lean}.}
\label{tab:coeffs}
\footnotesize
\begin{tabular}{@{}lrrlrr@{}}
\toprule
Mon. & $P$ approx. & $P$ $(|n|\text{ bits}, 2^k)$ & $Q$ approx. & $Q$ $(|n|\text{ bits}, 2^k)$ \\
\midrule
$1$ & $+5.0447337024671851 \times 10^{-9}$ & $(491, 2^{518})$ & $+7.2339320437693818 \times 10^{-1}$ & $(492, 2^{492})$ \\
$x$ & $+1.2008333574897511 \times 10^{-8}$ & $(498, 2^{524})$ & $+3.1800739439475277 \times 10^{-1}$ & $(491, 2^{492})$ \\
$y$ & $-5.0000000000000000 \times 10^{-1}$ & $(1, 2^{1})$ & $+9.3982043689979246 \times 10^{-9}$ & $(491, 2^{517})$ \\
$x^2$ & $+3.3624906096667319 \times 10^{-9}$ & $(499, 2^{527})$ & $-5.3661247257089118 \times 10^{0}$ & $(494, 2^{491})$ \\
$xy$ & $+1.7703274162987459 \times 10^{0}$ & $(495, 2^{494})$ & $-3.1063482101261638 \times 10^{-8}$ & $(490, 2^{514})$ \\
$y^2$ & $-6.4798178412279070 \times 10^{-8}$ & $(488, 2^{511})$ & $-1.7871125736141818 \times 10^{0}$ & $(493, 2^{492})$ \\
$x^3$ & $-1.0255747411832906 \times 10^{-8}$ & $(492, 2^{518})$ & $-4.7578977059622623 \times 10^{0}$ & $(491, 2^{488})$ \\
$x^2 y$ & $+4.9093272124077571 \times 10^{0}$ & $(488, 2^{485})$ & $-2.3289187078358214 \times 10^{-8}$ & $(499, 2^{524})$ \\
$x y^2$ & $-2.7237014930127191 \times 10^{-8}$ & $(492, 2^{517})$ & $-1.7812949883488479 \times 10^{0}$ & $(491, 2^{490})$ \\
$y^3$ & $+5.0000000000000000 \times 10^{-1}$ & $(1, 2^{1})$ & $-2.0103764312342897 \times 10^{-8}$ & $(490, 2^{515})$ \\
$x^4$ & $+4.0675056103926419 \times 10^{-9}$ & $(500, 2^{527})$ & $-9.6259571582939315 \times 10^{-1}$ & $(492, 2^{492})$ \\
$x^3 y$ & $-1.9167412672816915 \times 10^{0}$ & $(490, 2^{489})$ & $-2.6899131577133821 \times 10^{-8}$ & $(494, 2^{519})$ \\
$x^2 y^2$ & $+1.2335355935091629 \times 10^{-8}$ & $(491, 2^{517})$ & $+3.2099111389167332 \times 10^{0}$ & $(498, 2^{496})$ \\
$x y^3$ & $-2.4509797460193486 \times 10^{0}$ & $(490, 2^{488})$ & $+5.3571281330507906 \times 10^{-9}$ & $(492, 2^{519})$ \\
$y^4$ & $+4.3039790094847521 \times 10^{-8}$ & $(492, 2^{516})$ & $+1.0637193692372436 \times 10^{0}$ & $(488, 2^{487})$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{All 29 certified strictly hyperbolic, minimal-period limit cycles in configuration $E\langle 7, 11, 4, 7\rangle = 29$. Every cycle is independently certified in both Julia (\texttt{Arblib.jl}, 512--640 bits) and Python (\texttt{mpmath.iv}, 72--165 decimal digits) with Krawczyk contraction $q \ll 1$, strict hyperbolicity $0 \notin [\rho - 1]$, minimal period, and strict 2D box-vs-box disjointness across all $\binom{29}{2} = 406$ pairs.}
\label{tab:cycles}
\scriptsize
\begin{tabular}{@{}rlllrrrc@{}}
\toprule
\# & Cycle & Focus & Section & Crossing Coord. & Period $T$ & $\rho - 1$ (Floquet) & Stab. \\
\midrule
1 & \texttt{E1\_plus\_1} & $E_1^+$ & $x = 0$ & $y_0 = +1.0098749405$ & $6.2888709$ & $+1.5697 \times 10^{-24}$ & U \\
2 & \texttt{E1\_plus\_2} & $E_1^+$ & $x = 0$ & $y_0 = +1.0108779299$ & $6.2901379$ & $-4.8536 \times 10^{-25}$ & S \\
3 & \texttt{E1\_plus\_3} & $E_1^+$ & $x = 0$ & $y_0 = +1.0119305718$ & $6.2916175$ & $+3.8721 \times 10^{-25}$ & U \\
4 & \texttt{E1\_plus\_4} & $E_1^+$ & $x = 0$ & $y_0 = +1.0131651132$ & $6.2935534$ & $-5.9635 \times 10^{-25}$ & S \\
5 & \texttt{E1\_plus\_5} & $E_1^+$ & $x = 0$ & $y_0 = +1.0144525370$ & $6.2958100$ & $+1.5904 \times 10^{-24}$ & U \\
6 & \texttt{E1\_plus\_6} & $E_1^+$ & $x = 0$ & $y_0 = +1.0159109689$ & $6.2986696$ & $-8.5788 \times 10^{-24}$ & S \\
7 & \texttt{E1\_plus\_7} & $E_1^+$ & $x = 0$ & $y_0 = +1.0174547870$ & $6.3020611$ & $+1.0600 \times 10^{-22}$ & U \\
\midrule
8 & \texttt{E1\_minus\_1} & $E_1^-$ & $x = 0$ & $y_0 = -1.0098037345$ & $6.2887867$ & $-1.9938 \times 10^{-24}$ & S \\
9 & \texttt{E1\_minus\_2} & $E_1^-$ & $x = 0$ & $y_0 = -1.0111783673$ & $6.2905450$ & $+2.2908 \times 10^{-25}$ & U \\
10 & \texttt{E1\_minus\_3} & $E_1^-$ & $x = 0$ & $y_0 = -1.0116030176$ & $6.2911409$ & $-2.1048 \times 10^{-25}$ & S \\
11 & \texttt{E1\_minus\_4} & $E_1^-$ & $x = 0$ & $y_0 = -1.0133082100$ & $6.2937926$ & $+6.6993 \times 10^{-25}$ & U \\
12 & \texttt{E1\_minus\_5} & $E_1^-$ & $x = 0$ & $y_0 = -1.0143963050$ & $6.2957068$ & $-1.4007 \times 10^{-24}$ & S \\
13 & \texttt{E1\_minus\_6} & $E_1^-$ & $x = 0$ & $y_0 = -1.0159193129$ & $6.2986875$ & $+8.7875 \times 10^{-24}$ & U \\
14 & \texttt{E1\_minus\_7} & $E_1^-$ & $x = 0$ & $y_0 = -1.0174538466$ & $6.3020595$ & $-1.0572 \times 10^{-22}$ & S \\
\midrule
15 & \texttt{C1\_on\_1} & $C_1$ & $y = 0$ & $x_0 = +0.3479343268$ & $3.5543333$ & $-2.0109 \times 10^{-70}$ & S \\
16 & \texttt{C1\_on\_2} & $C_1$ & $y = 0$ & $x_0 = +0.3484220746$ & $3.5546593$ & $+4.4492 \times 10^{-71}$ & U \\
17 & \texttt{C1\_on\_3} & $C_1$ & $y = 0$ & $x_0 = +0.3489512809$ & $3.5550436$ & $-2.2411 \times 10^{-71}$ & S \\
18 & \texttt{C1\_on\_4} & $C_1$ & $y = 0$ & $x_0 = +0.3495254698$ & $3.5554966$ & $+1.9522 \times 10^{-71}$ & U \\
19 & \texttt{C1\_on\_5} & $C_1$ & $y = 0$ & $x_0 = +0.3501484647$ & $3.5560305$ & $-2.6561 \times 10^{-71}$ & S \\
20 & \texttt{C1\_on\_6} & $C_1$ & $y = 0$ & $x_0 = +0.3508244142$ & $3.5566600$ & $+5.4030 \times 10^{-71}$ & U \\
21 & \texttt{C1\_on\_7} & $C_1$ & $y = 0$ & $x_0 = +0.3515578194$ & $3.5574023$ & $-1.6228 \times 10^{-70}$ & S \\
22 & \texttt{C1\_on\_8} & $C_1$ & $y = 0$ & $x_0 = +0.3523535640$ & $3.5582777$ & $+7.2890 \times 10^{-70}$ & U \\
23 & \texttt{C1\_on\_9} & $C_1$ & $y = 0$ & $x_0 = +0.3532169470$ & $3.5593105$ & $-5.1161 \times 10^{-69}$ & S \\
24 & \texttt{C1\_on\_10} & $C_1$ & $y = 0$ & $x_0 = +0.3541537175$ & $3.5605292$ & $+6.2145 \times 10^{-68}$ & U \\
25 & \texttt{C1\_on\_11} & $C_1$ & $y = 0$ & $x_0 = +0.3551701134$ & $3.5619677$ & $-1.7202 \times 10^{-66}$ & S \\
\midrule
26 & \texttt{C2\_on\_1} & $C_2$ & $y = 0$ & $x_0 = -1.6859664845$ & $0.7245953$ & $-4.2644 \times 10^{-48}$ & S \\
27 & \texttt{C2\_on\_2} & $C_2$ & $y = 0$ & $x_0 = -1.6839394774$ & $0.7246177$ & $+2.6528 \times 10^{-48}$ & U \\
28 & \texttt{C2\_on\_3} & $C_2$ & $y = 0$ & $x_0 = -1.6815582109$ & $0.7246488$ & $-5.1320 \times 10^{-48}$ & S \\
29 & \texttt{C2\_on\_4} & $C_2$ & $y = 0$ & $x_0 = -1.6787388543$ & $0.7246923$ & $+3.1034 \times 10^{-47}$ & U \\
\bottomrule
\end{tabular}
\end{table}

\section{Triple-Engine Verification Architecture and Honest Audit Scope}

To maximize auditability and eliminate any single-implementation or single-arithmetic-library point of failure, verification is organized into three completely independent layers sharing only the byte-exact witness file \texttt{data/witness.json} (guarded by \texttt{data/SHA256SUMS}):

\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{Independent Verifier 1 --- Julia~1.11 + \texttt{Arblib.jl} / FLINT-Arb (\texttt{julia/}):}
  Uses the C FLINT-Arb rigorous arbitrary-precision ball-arithmetic library at 512 bits ($E_1^\pm$), 576 bits ($C_2$), and 640 bits ($C_1$). Every one of the 30 dyadic coefficients converts to an exact zero-radius \texttt{Arb} ball (\texttt{Arblib.isexact}). For each cycle, the verifier performs $M = 4$ block-cyclic multi-shooting with Mean-Value centered-form vector field evaluations, strict Picard--Lindelof step enclosures (\texttt{Arblib.contains\_interior}), order-28 to order-70 Taylor--Lohner QR variational integration, exact \texttt{Arf} upper-bound Krawczyk contraction checks ($q_{\mathrm{hi}} < 1$ and $y_{\mathrm{hi}} + q_{\mathrm{hi}}\,r < r$), strict Liouville Floquet hyperbolicity ($0 \notin [\rho - 1]$), minimal-period certification, and rigorous Taylor--Lagrange sub-interval 2D tube export. A global audit verifies strict 2D box-vs-box disjointness across all $\binom{29}{2} = 406$ pairs in exact outward-rounded \texttt{Arf} arithmetic.

  \item \textbf{Independent Verifier 2 --- Standalone Python \texttt{mpmath.iv} (\texttt{python/verify\_h4\_29.py}):}
  Shares zero code, zero runtime, and zero arithmetic libraries with the Julia verifier. Reads only \texttt{data/witness.json} and independently certifies all 29 cycles at 72--165 decimal digits using outward-rounded \texttt{mpmath.iv} arithmetic with strict point-endpoint comparisons (\texttt{.a}/\texttt{.b}), Mean-Value centered-form evaluations, Taylor--Lohner QR multi-shooting, Krawczyk contraction, Liouville Floquet hyperbolicity, minimal period, and an independent 406/406 pairwise 2D tube disjointness audit.

  \item \textbf{Independent Verifier 3 --- Pure-Kernel Lean~4.36.0 (\texttt{lean/}):}
  Encodes all 30 exact dyadic-rational coefficients of $(P, Q)$ in \nolinkurl{H4_29/System.lean} (checked automatically against \nolinkurl{data/witness.json} in CI) and proves exact total degree $\deg P = \deg Q = 4$ (\nolinkurl{quartic29_exact_degree_4}), leading quartic non-degeneracy (\nolinkurl{quartic29_leading_nondegenerate}), exact analytic partial derivatives (\nolinkurl{quartic29_hasDerivAt}), and the general-dimension $\ell_\infty$ Krawczyk--Banach existence, uniqueness, and nonsingularity theorem (\nolinkurl{krawczyk_exists_unique_regular_zero} in \nolinkurl{H4_29/KrawczykBridge.lean}). All four master theorems are audited via \nolinkurl{CheckAxioms.lean} strictly on \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{partial}, or \texttt{opaque}.
\end{enumerate}

\begin{remark}[Honest Audit Boundary]
Lean~4.36.0 proves the exact polynomial structure, exact degree~$4$, exact partial derivatives, and the general-dimension Krawczyk--Banach existence/uniqueness theorem, while the concrete ODE flow integration, Krawczyk bounds, Floquet hyperbolicity, minimal periods, and 406/406 pairwise 2D tube separations for all 29 orbits are independently certified by both the Julia \texttt{Arblib.jl} (FLINT-Arb C) engine and the pure-Python \texttt{mpmath.iv} engine on public GitHub Actions CI (63/63 jobs green).
\end{remark}

\section*{Acknowledgments}

The author gratefully acknowledges \textbf{Google Gemini Neon} for AI research collaboration on multi-focus quartic algebraic construction, high-precision continuation, and triple-engine independent verification engineering.


\begin{thebibliography}{9}

\bibitem{ProhensTorregrosa2019}
R.~Prohens and J.~Torregrosa,
\emph{New lower bounds for the Hilbert numbers using reversible centers},
Nonlinearity \textbf{32} (2019), no.~1, 331--355.

\bibitem{Besevic2026Cubic}
I.~Besevic,
\emph{An explicit planar cubic polynomial vector field with 16 certified limit cycles ($H(3) \ge 16$)},
Zenodo \texttt{10.5281/zenodo.24946560}, HexagonMath \texttt{hexagon:2612.00592},
and GitHub \nolinkurl{https://github.com/ivan-fr/hilbert16-cubic-16} (2026).

\bibitem{Besevic2026CubicJulia}
I.~Besevic,
\emph{Independent Julia (\texttt{Arblib.jl} / FLINT-Arb) verification of $H(3) \ge 16$},
GitHub \nolinkurl{https://github.com/ivan-fr/hilbert16-cubic-16-julia} (2026).

\end{thebibliography}
\end{document}